\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Infinite rings whose zero-divisor graphs have finite determining number},
  pdfauthor={Responsible person: Yufeng Liu}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\cc}{\mathfrak{c}}
\DeclareMathOperator{\Det}{Det}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Lim}{Lim}
\newcommand{\ev}{\mathrm{ev}}
\newcommand{\lv}{\mathrm{lv}}

\title{Infinite rings whose zero-divisor graphs\\ have finite determining number}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{Version 2, 31 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Sabeel and Paramasivam asked whether there is an infinite commutative ring $R$, not an integral domain, whose zero-divisor graph $\Gamma(R)$ has finite determining number (Problem~5.1 of \emph{Ars Combinatoria} 168 (2026), 29--48). The answer is yes. For a Boolean ring $B$ the graph automorphisms of $\Gamma(B)$ are exactly the ring automorphisms of $B$, so any infinite rigid Boolean ring, whose existence is classical (J\'onsson 1951), gives $\Det(\Gamma(B))=0$. We observe that moreover every value occurs: for each $k\ge 0$ there is such a ring with $\Det(\Gamma(R))=k$. We include a short construction in ZFC of an infinite atomless rigid Boolean ring, and the main results (Theorems~\ref{main}, \ref{prod}, \ref{rigid} and Lemma~\ref{aut}) are formally verified in Lean~4.
\end{abstract}

\section{Introduction}
For a commutative ring $R$ the zero-divisor graph $\Gamma(R)$ of Anderson and Livingston~\cite{al} has as vertices the nonzero zero-divisors of $R$, two distinct vertices being adjacent when their product is $0$. A set $S$ of vertices of a graph $G$ is \emph{determining} if the only automorphism of $G$ fixing every element of $S$ is the identity, and $\Det(G)$ is the least cardinality of a determining set~\cite{boutin}.

Sabeel and Paramasivam~\cite{sp} proved that for a Noetherian ring $R$ (not a domain) $\Det(\Gamma(R))$ is finite if and only if $R$ is finite, and asked (Problem~5.1) whether some infinite ring that is not a domain has $\Det(\Gamma(R))<\infty$, describing the question as open in the non-Noetherian case.

\begin{theorem}\label{main}
For every integer $k\ge 0$ there is an infinite commutative ring $R$, not an integral domain, with $\Det(\Gamma(R))=k$.
\end{theorem}

The ring is $B\times\F_2^{2^k}$, where $B$ is an infinite atomless rigid Boolean ring (\emph{rigid}: the identity is its only automorphism). The existence of infinite rigid Boolean algebras goes back to 1951~\cite{jonsson,katetov}, so the existence of \emph{some} ring answering the question is an immediate consequence of classical results together with Lemma~\ref{aut}; the point of this note is to record that consequence, to obtain every value of $k$, and to give machine-checked proofs. The construction in Section~\ref{sec:rigid} is included to keep the note self-contained; no priority is claimed for it. Since $R$ is infinite, the metric dimension of $\Gamma(R)$ is infinite by~\cite{prr}, so these rings also have determining number different from metric dimension.

\section{Boolean rings}
\begin{lemma}\label{aut}
Let $B$ be a Boolean ring. Restriction to the nonzero zero-divisors is a group isomorphism from $\Aut(B)$ onto $\Aut(\Gamma(B))$.
\end{lemma}
\begin{proof}
The vertices of $\Gamma(B)$ are the elements other than $0,1$. For vertices $u,v$ one has $uv=u$ if and only if every neighbour of $v$ is a neighbour of $u$: one direction is clear, and if $u(1+v)\ne 0$ and $v\neq 0,1$, then $1+v$ is a neighbour of $v$ that is not a neighbour of $u$. Hence a graph automorphism, extended by $0\mapsto 0$ and $1\mapsto 1$, preserves the order $u\le v\Leftrightarrow uv=u$ in both directions. An order automorphism of a Boolean ring preserves meets and complements, hence is a ring automorphism. The converse direction is obvious.
\end{proof}

An \emph{atom} is an element $x\ne 0$ such that $yx=y$ implies $y\in\{0,x\}$; $B$ is \emph{atomless} if it has none.

\begin{theorem}\label{prod}
Let $B$ be an atomless rigid Boolean ring and $m\ge 1$. Then $\Det(\Gamma(B\times\F_2^m))=\lceil\log_2 m\rceil$.
\end{theorem}
\begin{proof}
Let $\delta_i$ be the unit vectors of $\F_2^m$. Since $B$ is atomless, the atoms of $A=B\times\F_2^m$ are the $(0,\delta_i)$, so an automorphism $f$ of $A$ permutes them: $f(0,\delta_i)=(0,\delta_{\sigma i})$. Since $x\cdot(0,\delta_i)$ equals $(0,\delta_i)$ or $0$ according to the $i$-th coordinate of the second component of $x$, the second component of $f(x)$ is that of $x$ with coordinates permuted by $\sigma$. The element $(0,1)$ is the sum of the atoms, hence fixed, and therefore so is $(1,0)$. Thus $f$ maps $B\times 0$ to itself and induces an automorphism of $B$, which is the identity. Finally $f(0,s)$ has first component $0$, because $f(0,s)=f(0,s)\,f(0,1)=f(0,s)\cdot(0,1)$. Consequently $f(b,s)=(b,\sigma s)$, and every permutation $\sigma$ occurs.

By Lemma~\ref{aut} the case $m=1$ is clear. For $m\ge 2$, a set $S$ of vertices is determining if and only if no nonidentity permutation fixes the second components $s\in\F_2^m$ of all elements of $S$, that is, if and only if the $m$ vectors $(s_i)_{(b,s)\in S}$, $1\le i\le m$, are pairwise distinct (otherwise a transposition fixes $S$). This requires $2^{|S|}\ge m$. Conversely, let $r=\lceil\log_2 m\rceil$, index the coordinates by $0,\dots,m-1$, and let $s^{(j)}$, $0\le j<r$, be the vector whose $i$-th entry is the $j$-th binary digit of $i$. The elements $(0,s^{(j)})$ are vertices and separate all coordinates.
\end{proof}

\section{An infinite atomless rigid Boolean ring}\label{sec:rigid}
Put $D=\Q\cap(0,1)$ and $\cc=2^{\aleph_0}$. For $L$ with $D\subseteq L\subseteq(0,1)$ let $B_L$ be the ring of functions $[0,1)\to\F_2$ generated by the indicators $e_a$ of $[0,a)$, $a\in L\cup\{1\}$. Every $f\in B_L$ is constant on a right neighbourhood of each point and on a left neighbourhood $(x-\varepsilon,x)$ of each $x\in(0,1]$. It follows that $B_L$ is infinite and atomless: a nonzero $f$ equals $1$ on some interval, and $e_u+e_v$ for suitable $u<v$ in $D$ is a nonzero element strictly below $f$.

\subsection*{Characters}
A \emph{character} is a ring homomorphism $\chi\colon B_L\to\F_2$; put $\pi(\chi)=\inf\{a\in L\cup\{1\}:\chi(e_a)=1\}$. Since $e_ae_b=e_a$ for $a\le b$, we have $\chi(e_a)=0$ for $a<\pi(\chi)$ and $\chi(e_a)=1$ for $a>\pi(\chi)$. Hence $\chi$ is determined by $p=\pi(\chi)$ and, if $p\in L\cup\{1\}$, by $\chi(e_p)$. Note that $\chi(e_1)=1$ always. So at most two characters share a value of $\pi$, and only one if that value is not in $L$. Moreover $\pi$ is continuous for pointwise convergence of characters: given $p=\pi(\chi)$ and $\varepsilon>0$, take $a,b\in D$ with $p-\varepsilon<a<p<b<p+\varepsilon$ (omitting $a$ if $p=0$ and $b$ if $p=1$); every character agreeing with $\chi$ on $e_a$ and $e_b$ has its value of $\pi$ in $[a,b]$ (with the obvious one-sided reading if $a$ or $b$ is omitted).

For $t\in[0,1)$ let $\ev_t(f)=f(t)$, and for $x\in(0,1]$ let $\lv_x(f)$ be the value of $f$ just to the left of $x$. These are characters with $\pi(\ev_t)=t$, $\pi(\lv_x)=x$; we have $\ev_t\to\ev_{t_0}$ as $t\downarrow t_0$, $\ev_t\to\lv_x$ as $t\uparrow x$, and $\ev_x\ne\lv_x$ for $x\in L$.

\subsection*{The choice of $L$}
For $f\colon D\to\R$ and $t\in(0,1)$ let $\Lim_f(t)=\lim_{q\to t,\,q\in D}f(q)$ when it exists (if $t\in D$ the value $q=t$ is allowed, so the limit is then $f(t)$), and let $E_f$ be the set of $t\in(0,1)$ at which $\Lim_f(t)$ exists and differs from $t$. Call $f$ \emph{good} if $|E_f|=\cc$ and $\Lim_f$ takes each value at most twice on $E_f$. There are at most $\cc$ good functions; well-order them so that each has fewer than $\cc$ predecessors, and write them $f_i$. Choose recursively $x_i\in E_{f_i}$, with $y_i=\Lim_{f_i}(x_i)$, such that
\[x_i\notin D\cup\{x_j:j<i\}\cup\{y_j:j<i\},\qquad y_i\notin D\cup\{x_j:j<i\}.\]
This is possible: the set excluded for $x_i$ has fewer than $\cc$ elements, and at most twice as many points of $E_{f_i}$ violate the condition on $y_i$. Let $L=D\cup\{x_i\}$. Then $y_i\notin L$ for all $i$: we have $y_i\notin D$ and $y_i\ne x_j$ for $j<i$; $y_i\ne x_i$ as $x_i\in E_{f_i}$; and $y_i\ne x_j$ for $j>i$ by the choice of $x_j$.

\begin{theorem}\label{rigid}
For this $L$ the ring $B_L$ is rigid.
\end{theorem}
\begin{proof}
Suppose $\varphi\ne\mathrm{id}$ is an automorphism. There is $c\ne 0$ with $c\,\varphi(c)=0$: choose $g$ with $\varphi g\ne g$; if $g(1+\varphi g)\ne0$ take $c=g(1+\varphi g)$, and otherwise $c=g(1+\varphi^{-1}g)$. In the second case $c\ne0$: if both elements vanished, then $g=g\,\varphi g$, and applying $\varphi$ to $g(1+\varphi^{-1}g)=0$ gives $\varphi g=g\,\varphi g$, so $\varphi g=g$. Fix $0<a<b<1$ in $D$ with $c=1$ on $[a,b)$; then $\varphi c=0$ there.

Let $G(\chi)=\pi(\chi\circ\varphi^{-1})$, $h(t)=G(\ev_t)$ and $k(x)=G(\lv_x)$. By continuity of $\pi$, $h$ has right limit $h(t)$ at every $t\in[0,1)$ and left limit $k(x)$ at every $x\in(0,1]$. Hence the set $J=\{t\in(0,1):h(t)\ne k(t)\}$ is countable: for each $n$ the points with $|h-k|>1/n$ have no accumulation point in $[0,1]$. Indeed, if such points $t_j\ne s$ converged to $s$, then, passing to a subsequence on one side of $s$, $h$ would have a limit $\ell$ at $s$ from that side; hence $h(t_j)\to\ell$, and also $k(t_j)\to\ell$, since $k(t_j)$ is a limit of values of $h$ at points arbitrarily close to $t_j$. Let $F=h|_D$. For $t\in(0,1)$ the limit $\Lim_F(t)$ exists if and only if $h(t)=k(t)$, and then equals $h(t)$.

Let $t\in(a,b)\setminus J$. If $h(t)\in(a,b)$, choose $u,v\in D\cap(a,b)$ with $u<h(t)<v$ and put $\chi=\ev_t\circ\varphi^{-1}$. Then $\chi(e_u+e_v)=1$ and $\chi(\varphi c)=c(t)=1$, although $(e_u+e_v)\,\varphi c=0$. So $h(t)\notin(a,b)$, whence $h(t)\ne t$ and $t\in E_F$. Therefore $|E_F|=\cc$. The characters $\ev_t\circ\varphi^{-1}$ are distinct for distinct $t$ and at most two of them share a value of $\pi$, so $F$ is good, say $F=f_i$. For $x=x_i$ we get $h(x)=k(x)=y_i\notin L$. Thus $\ev_x\circ\varphi^{-1}$ and $\lv_x\circ\varphi^{-1}$ have the same value of $\pi$, outside $L$, so they coincide; hence $\ev_x=\lv_x$, contradicting $x\in L$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Take $B=B_L$ and $R=B\times\F_2^{2^k}$. Then $R$ is infinite, is not a domain since $(1,0)(0,1)=0$, and $\Det(\Gamma(R))=k$ by Theorems~\ref{prod} and~\ref{rigid}.
\end{proof}

\section{Remarks on the finite case}
For the finite Boolean ring $\F_2^n$ the argument of Theorem~\ref{prod} gives $\Det(\Gamma(\F_2^n))=\lceil\log_2 n\rceil$ for $n\ge 2$. This is not new: it is the fixing number computed by Ou, Wong, Tian and Zhou~\cite{owtz}. We note that the proof of Theorem~4.8 in~\cite[p.~41]{sp} ends with $\Det(\Gamma(\mathbb{Z}_2^n))=\lfloor n/2\rfloor$, and the following paragraph states that $\Det(\Gamma(\mathbb{Z}_2^5))\le 2$; the correct values for $n=3$ and $n=5$ are $2$ and $3$. The inequality stated as Theorem~4.8, and the conclusion there that $\Det$ and metric dimension differ for $\mathbb{Z}_2^5$, remain true.

\section{Formal verification}
Theorems~\ref{main}, \ref{prod}, \ref{rigid} and Lemma~\ref{aut} are verified in Lean~4 (v4.36.0) with Mathlib v4.36.0, in the repository
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}
\end{center}
commit \path{7a1740cff42ef7694a46af58dabd139c1d7c60c6}:
\begin{itemize}\raggedright
\item \path{Proofs/DetDefs.lean}: definitions and Lemma~\ref{aut};
\item \path{Proofs/DetProd.lean}: Theorem~\ref{prod} (\path{detNum_prod_fin});
\item \path{Proofs/DetRigidAlg.lean}: Section~\ref{sec:rigid} (\path{exists_rigid_atomless_booleanRing});
\item \path{Proofs/DetMain.lean}: Theorem~\ref{main} (\path{exists_infinite_detNum_eq}).
\end{itemize}
The command \path{lake build Proofs.Check.DetMain} restates the results and prints their axioms: only \path{propext}, \path{Classical.choice} and \path{Quot.sound}.

\section*{Acknowledgments}
This note and its Lean~4 formalization were produced primarily by AI (Claude and other models) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}